\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1.1in]{geometry}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[Upper R\'enyi dimension and dyadic energy bounds]{Positive upper R\'enyi dimension and dyadic energy bounds for multiplicatively invariant circle measures}
\hypersetup{pdfauthor={Shiwei Chen},pdftitle={Positive upper R\'enyi dimension and dyadic energy bounds for multiplicatively invariant circle measures}}

\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID: \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}

\date{December 18, 2026}

\begin{document}

\begin{abstract}
Let $\mu$ be a probability measure on the circle with a nonzero continuous part, invariant under multiplication by two multiplicatively independent integers greater than one. We prove that its upper R\'enyi dimension is positive for every $0<q<1/2$, without any entropy or ergodicity assumption. For $j+1$ multiplicatively independent generators, the conclusion holds for every invariant probability with a nonzero continuous part and every $0<q<j/(j+1)$.
The proof bounds the number of simultaneous visits of two nearby points to a common list of cells. It uses Habegger's approximation theorem and graphs with no short cycles. For doubling and tripling, a separate incidence argument using Rhin's exponent gives an explicit positive bound for $0<q<263/788$ and in particular $\overline D_{1/3}(\mu)\ge 1/16800$.
We also give lower dimension bounds under hypotheses on Shannon entropy growth. For doubling and tripling we prove weighted divergence results for pinned dyadic energies and for fields converging almost surely to one. Finally, we construct a purely atomic jointly invariant measure whose exact $6^h$-grid cell tables are realized at every finite horizon $h$ by an absolutely continuous probability that is simultaneously $1/h$-nearly invariant in total variation under both $T_2$ and $T_3$.
\end{abstract}

\maketitle

\section{Introduction and main results}

Write $T_d x=dx\bmod 1$ on the circle $\T=\R/\Z$, represented by $[0,1)$, and let $\lambda_{\T}$ denote Haar probability. We consider Borel probabilities $\mu$ invariant under both $T_p$ and $T_r$, where $p,r\ge2$ are multiplicatively independent integers. Thus $p^a r^b=1$ for integers $a,b$ forces $a=b=0$. The generators may have common prime factors.

Furstenberg's measure rigidity conjecture~\cite{Furstenberg1967} asks whether every atomless, jointly ergodic such probability is Haar. Under joint ergodicity and positive entropy for one generator, Rudolph~\cite{Rudolph1990} proved this conclusion for coprime generators (see also Lyons~\cite{Lyons1988} for the positive-entropy and exactness picture). Johnson~\cite{Johnson1992} extended Rudolph's theorem to nonlacunary semigroups, including all the pairs considered here; in the related setting of Furstenberg's intersection conjecture, $L^q$ and R\'enyi dimensions play a central role in the proofs of Shmerkin~\cite{Shmerkin2019} and Wu~\cite{Wu2019}. The question we address is how much mass can be concentrated on a short list of cells when the entropy rate may vanish.

For an atomless ergodic $T_p$-invariant probability, Hochman~\cite[Theorem~1.2]{Hochman2026} proves density of almost every $T_r$-orbit even at zero entropy, though orbit density alone gives no quantitative estimate for the masses of the cells visited. For a single invariant map, Badea and Grivaux~\cite[Theorem~1.5]{BadeaGrivaux2023} show that generically an atomless $T_p$-invariant law has $\limsup_n |\widehat\mu(r^n)|>0$. Our estimates use both invariances to give the same law to a family of observations at each scale.

\subsection*{Entropy and dimension}
For integers $m\ge0$ and $0\le u<p^m$, set
\[
 I_m^p(u)=[u/p^m,(u+1)/p^m),\qquad P_m(u)=\mu(I_m^p(u)).
\]
Use the convention $0\log 0=0$. In bits, the Shannon and R\'enyi entropies are
\[
 H_m=-\sum_u P_m(u)\log_2 P_m(u),\qquad
 H_q(m)=\frac{1}{1-q}\log_2\sum_u P_m(u)^q \quad (0<q<1).
\]
Define
\[
 \overline D_q(\mu)=\limsup_{m\to\infty}\frac{H_q(m)}{m\log_2 p},
 \qquad
 \underline D_q(\mu)=\liminf_{m\to\infty}\frac{H_q(m)}{m\log_2 p}.
\]
When the limsup and liminf agree, write $D_q(\mu)$ for their common value. These dimensions are independent of the integer base. Match each depth to a grid of comparable mesh in the other base. Their common refinement splits each cell into at most a bounded number $K$ of pieces. By concavity, splitting a mass $a$ changes its contribution to the partition sum from $a^q$ to a number in $[a^q,K^{1-q}a^q]$. Thus the entropies differ by $O(1)$, as do the normalizing denominators.

We say that $\mu$ has a \emph{nonzero continuous part} if it assigns positive mass to the complement of its countable set of atoms. For instance, the Haar lower bound in the semigroup case of Burton and Juschenko~\cite[Theorem~0.2]{BurtonJuschenko2026} is weighted by upper Shannon entropy dimension, which vanishes when $H_m=o(m)$. For $q<1$, the sum defining $H_q(m)$ can still be large because many cells have small positive masses.

\subsection*{Dimension bounds}

\begin{theorem}\label{thm:main-renyi}
Let $p, r \ge 2$ be multiplicatively independent integers, and let $\mu$ be a $T_p$- and $T_r$-invariant probability measure on $\T$ with a nonzero continuous part. Then
\begin{equation}\label{eq:main-pos}
  \overline{D}_q(\mu) > 0 \qquad \text{for every } 0 < q < \tfrac{1}{2}.
\end{equation}
More precisely, for every $0<\alpha<1$ there is a finite $D=D(p,r,\alpha)>0$, independent of $\mu$, such that for every $0<q<1$,
\begin{equation}\label{eq:main-quant}
  \overline{D}_q(\mu) \ge \frac{\alpha - q/(1-q)}{D}.
\end{equation}
More generally, let $j\ge1$ and let $\mu$ be a probability on $\T$ with a nonzero continuous part, invariant under $T_p,T_{r_1},\dots,T_{r_j}$ for $j+1$ multiplicatively independent integers $p,r_1,\dots,r_j\ge2$. Then $\overline D_q(\mu)>0$ for every $0<q<j/(j+1)$.
\end{theorem}

We observe the orbit of each point under products $T_p^aT_r^b$ of comparable expansion. For two nearby points, the differences of the observations are predictable from their original separation. Section~\ref{sec:coding} uses this fact to encode points whose observations fall mostly in one short list of cells. A counting bound for simultaneous visits forces substantial mass outside the list at infinitely many depths. To obtain lists of nearly linear size in the number of rows we use Matveev's estimate~\cite{Matveev2000,BMS2006} and Habegger's approximation theorem~\cite{Habegger2018}. The resulting $D$ is existential.

For doubling and tripling, Section~\ref{sec:explicit} gives an incidence argument independent of Habegger's theorem, using Rhin's exponent~\cite{Rhin1987}. It gives the following explicit constants.

\begin{theorem}\label{thm:explicit-23}
Let $\mu$ be a $T_2$- and $T_3$-invariant probability measure on $\T$ with a nonzero continuous part. Then for every $0 < q < 1$,
\begin{equation}\label{eq:explicit-23}
  \overline{D}_q(\mu) \ge \max\!\left\{0,\ \frac{\frac{1}{2} - \frac{q}{1-q}}{8},\ \frac{\frac{263}{525} - \frac{q}{1-q}}{16}\right\}.
\end{equation}
In particular, $\overline{D}_{1/3}(\mu) \ge 1/16800$, and $\overline{D}_q(\mu) > 0$ for all $0 < q < 263/788$.
\end{theorem}

The bound on simultaneous visits holds for the same list at every sufficiently deep cut. In Section~\ref{sec:liminf} we use this uniformity to obtain a lower dimension estimate when the growth of Shannon entropy is known at all large depths.

\begin{corollary}\label{cor:liminf}
Assume the two-generator hypotheses of Theorem~\ref{thm:main-renyi}. For each $0<\alpha<1$ take the constant $D=D(p,r,\alpha)$ supplied by the list construction in Section~\ref{sec:definable}. Let $0<\beta<1$ and $0<q<1$.
\begin{enumerate}[leftmargin=2em]
  \item If $\limsup_{m\to\infty} \frac{\log H_m}{\log m} = \beta$, then $\overline{D}_q(\mu) \ge \bigl(\alpha - (1-\beta)\frac{q}{1-q}\bigr)/D$ and hence $\overline{D}_q(\mu) > 0$ for $0 < q < 1/(2-\beta)$.
  \item If $H_m = m^{\beta + o(1)}$, the same lower bound holds for $\underline{D}_q(\mu)$.
  \item If $H_m \ge m^{\beta - o(1)}$ (for instance, if for some $c>0$ and all large $m$, $\max_u P_m(u) \le 2^{-c m^\beta}$), then $\underline{D}_q(\mu) \ge \bigl(\alpha - \frac{1-\beta}{\beta}\frac{q}{1-q}\bigr)/D$, giving $\underline{D}_q(\mu) > 0$ for all $0 < q < \beta$.
\end{enumerate}
\end{corollary}

For two generators the unconditional conclusion concerns a limsup. These arguments leave open both unconditional positivity of the liminf and the range $1/2\le q<1$ for the limsup. They do not establish positive Shannon entropy or resolve Furstenberg's measure rigidity conjecture.

\subsection*{Dyadic energies for doubling and tripling}
In Part~II we take $(p,r)=(2,3)$. Let $V_k$ be the real step functions on the depth-$(k+1)$ dyadic grid satisfying $g(x+1/2)=-g(x)$. For $l\ge0$ call $\psi\in V_l$ a pin and write $\Delta=\int\psi\,d\mu$. Define $E$ for all fields and $C_k(\psi)$ for pins with $\Delta\ne0$ by
\[
  E(g) = \int_{\T} (g - g \circ T_3)^2\,d\mu, \qquad
  C_k(\psi) = \min_{\substack{g \in V_k \\ \int g\psi\,d\mu = 1}} E(g) \qquad (k \ge l).
\]
The constraint is met by $\psi/\int\psi^2\,d\mu$, so the minimum exists by finite-dimensional least squares on this affine subspace. For Haar measure every pin has zero imbalance, so $C_k(\psi)$ is defined only for pins with $\Delta\ne0$.

Write $D_i$ for the binary digits of $x$, using the terminating expansion at dyadic rationals. Put $S=(-1)^{D_1}$ and define the reverse forecasts by
\[
 f_k=\E_\mu[S\mid D_2,\ldots,D_{k+1}],\qquad g_k^{\rm f}=S f_k\in V_k,\qquad k\ge0.
\]
Use zero on suffixes of probability zero. We call fields $g_k\in V_k$ \emph{calibrated} if $g_k\to1$ almost surely. We compare the energies of these forecasts with the minima over all fields satisfying the pin constraint.

\begin{theorem}\label{thm:energy}
Let $\mu$ be a $T_2$- and $T_3$-invariant probability measure on $\T$.
\begin{enumerate}[leftmargin=2em]
  \item \emph{(Pinned minima.)} Suppose $\mu$ has a nonzero continuous part. For every $l\ge0$, every $\psi\in V_l$ with $\Delta\ne0$, and every $0<\kappa<1/4$, set $k_s=\lfloor\kappa\log_2 s\rfloor$. Then, starting sufficiently late that $k_s\ge l$,
  \begin{equation}\label{eq:pinned-energy}
    \sum_{s \text{ large}} 2^{s + k_s} C_{k_s}(\psi) = \infty.
  \end{equation}
  In particular, $C_k(\psi) > 0$ for all $k \ge l$, and for every $A > 4$ we have $C_k(\psi) > 2^{-2^{Ak}}$ for infinitely many $k$.
  \item \emph{(Calibrated fields.)} If $\mu$ is atomless and $g_k \in V_k$ satisfies $g_k(x) \to 1$ $\mu$-almost surely, then
  \begin{equation}\label{eq:cal-energy}
    \sum_{k \ge 1} 2^{\zeta k} E(g_k) = \infty \qquad \text{for every } \zeta > 2
  \end{equation}
  and for every $\zeta>1$ if all fields take values in $\{-1,1\}$. If, in addition, this atomless law has zero entropy rate, i.e. $H_m/m\to0$, the reverse forecasts are calibrated and satisfy~\eqref{eq:cal-energy}.

  For every jointly invariant $\mu$, including laws with atoms or positive entropy rate,
  \[
     \sum_{k\ge0} E(g_k^{\rm f})\le 8\ln 3.
  \]
  For every $l\ge0$, every $\psi\in V_l$ with $\Delta\ne0$, every $k\ge l$ and every minimizer $h_k$ of $C_k(\psi)$,
  \begin{equation}\label{eq:decomp}
    E(g_k^{\rm f})=\Delta^2 C_k(\psi)+E(g_k^{\rm f}-\Delta h_k).
  \end{equation}
  Consequently $\Delta^2\sum_{k\ge l} C_k(\psi)\le 8\ln 3$.

  \item \emph{(Nearly invariant absolutely continuous horizons.)} Take $l=0$ and $\psi=1_{[0,1/2)}-1_{[1/2,1)}$. There exists a purely atomic, jointly invariant probability $\mu_*$ with full support and $\int\psi\,d\mu_*=1/2$ such that
  \[
    H_m\asymp\log(m+1),\qquad D_q(\mu_*)=1\quad(0<q<1),\qquad
    C_k(\psi)\asymp\frac{2^{-k}}{k+1}.
  \]
  For every $h\ge1$ an absolutely continuous probability $\nu_h$ realizes the exact $6^h$-cell table of $\mu_*$, including all commuting identities whose sets and pullbacks are unions of these cells. Moreover,
  \[
    \sup_{E\ \mathrm{Borel}}\big|(T_i)_*\nu_h(E)-\nu_h(E)\big|\le 1/h\qquad (i=2,3).
  \]
\end{enumerate}
\end{theorem}

The weighted divergence in part~(1) is consistent with the unweighted upper bound. In part~(2) the residual term in~\eqref{eq:decomp} prevents a direct inference of the same weighted divergence for the minima. Section~\ref{sec:counterexample} proves part~(3), showing that exact finite-horizon cell tables and $O(1/h)$ total-variation near-invariance under both maps do not force an atomless weak-$*$ limit. Appendix~\ref{sec:matrix} gives the finite matrix for the pinned minimum.

\section*{Part I. Upper and lower R\'enyi dimensions}

\section{Coding with one list at every cut}\label{sec:coding}

Put $\theta=\log_p r\notin\Q$, $N=2^s$ and $B=\lfloor N/(4(1+\theta))\rfloor$. We work with integers $s\ge s_0$, increasing $s_0$ as needed, so that $B\ge1$ and $3N/4-2\ge0$. For each cut $n\ge N$ and row $0\le b<B$, define
\[
  Y_{n,b}(x) = T_p^{n - 2 - \lfloor b\theta \rfloor} T_r^b x, \qquad u_b = p^{\{b\theta\}} \in [1, p).
\]
Since $b\theta<N/4$, every exponent is nonnegative. For real representatives $x,y\in[0,1)$ with $p^{-n-1}\le x-y\le p^{-n}$ the difference before reduction modulo one is
\begin{equation}\label{eq:unreduced}
  c\, u_b, \qquad c = (x - y)p^{n-2} \in [p^{-3}, p^{-2}].
\end{equation}
This lies in $[p^{-3},p^{-1})\subset (0,1/2)$. We have $Y_{n,b}=Y_{N,b}\circ T_p^{n-N}$ and, whenever $b+1<B$,
\[
  T_r Y_{n,b} = T_p^{\lfloor (b+1)\theta \rfloor - \lfloor b\theta \rfloor} Y_{n,b+1}.
\]

Let $m_s,L_s$ be positive integers with $L_s\le p^{m_s}$ and put $\delta_s=p^{-m_s}$. We say that the \emph{pair bound} holds if, for every sufficiently large $s$, for every list $\mathcal L_s$ of at most $L_s$ cells of depth $m_s$, and for every fixed $c\in[p^{-3},p^{-2}]$, at most $B/4$ rows $b$ admit an ordered pair of left endpoints $x_{\rm cell},y_{\rm cell}$ from the list and a wrap $w\in\{0,1\}$ such that
\begin{equation}\label{eq:cell-approx}
  |x_{\rm cell}+w-y_{\rm cell}-c u_b|\le 2\delta_s .
\end{equation}
The pair and the wrap may depend on $b$. By~\eqref{eq:unreduced}, for every $n\ge N$ and every $x,y$ as above, a simultaneous visit of $Y_{n,b}(x)$ and $Y_{n,b}(y)$ to the list gives such a pair. Indeed reduction modulo one subtracts either zero or one from their difference, and replacing each reading by a left endpoint costs at most $\delta_s$.

\begin{lemma}\label{lem:coding}
Suppose the pair bound holds for all $s\ge s_0$. At each such $s$ fix any one list $\mathcal L_s$ of at most $L_s$ cells and put $t_s=1-\mu(\bigcup\mathcal L_s)$. For $n\ge N$ let $F_{s,n}$ consist of those $x$ for which at least $3/8$ of the rows miss this list, i.e. $Y_{n,b}(x)\notin\bigcup\mathcal L_s$. The following conclusions hold.
\begin{enumerate}[leftmargin=2em]
  \item For all $s\ge s_0$ and $n\ge N=2^s$, $\mu(F_{s,n})=a_s\le (8/3)t_s$ is independent of $n$.
  \item For all $s\ge s_0$ and integers $M>N$, with $h_2$ denoting binary entropy,
  \begin{equation}\label{eq:entropy-step}
    H_M \le H_N + 1 + (M - N)\bigl(h_2(a_s) + a_s \log_2 p\bigr).
  \end{equation}
  \item If $\mu$ has a nonzero continuous part, then
  \begin{equation}\label{eq:tail-div}
    \sum_{s \ge s_0} 2^s t_s = \infty.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Because $Y_{n,b}(x) = Y_{N,b}(T_p^{n-N} x)$ and $\mu$ is $T_p$-invariant, the distribution of the missed fraction is independent of $n \ge N$, and its expectation equals $t_s$ by joint invariance of $\mu$. Markov's inequality gives $\mu(F_{s,n}) = a_s \le \frac{8}{3}t_s$.

Moreover, two points $x, y \notin F_{s,n}$ cannot satisfy $p^{-n-1} \le |x-y| \le p^{-n}$, since otherwise the fraction of rows $b$ where both $Y_{n,b}(x)$ and $Y_{n,b}(y)$ land in $\bigcup \mathcal{L}_s$ would exceed $1 - 2(3/8) = 1/4$, contradicting the pair bound.

To prove~\eqref{eq:entropy-step}, begin with the half-open depth-$N$ cell $J_N$ containing $x$. Given an interval $J_n$ containing $x$ of length at most $p^{-n}$, report the flag $1_{F_{s,n}}(x)$. On a bad flag subdivide $J_n$ into $p$ equal parts and report the part containing $x$, assigning a shared endpoint to the part on its right. Retain any included final endpoint in the last part. A singleton needs no subdivision.

On a good flag, $G_n=J_n\setminus F_{s,n}$ has diameter at most $p^{-n-1}$ by the separation just proved. Ignore empty branches and set
\[
 J_{n+1}=J_n\cap[0,1)\cap[\inf G_n,\inf G_n+p^{-n-1}].
\]
This interval contains $G_n$ and is determined by the previous finite history and the flag. On either branch the intervals are nested, with length at most $p^{-n-1}$ at the new depth. Thus no information about alignment with the standard grid is needed until depth $M$. There $J_M$ meets at most two half-open cells of depth $M$, costing at most one further bit. The chain rule bounds each flag's conditional entropy by $h_2(a_s)$ on average, with an additional cost of at most $a_s\log_2 p$ for the subdivision. This proves~\eqref{eq:entropy-step}.

For~\eqref{eq:tail-div}, specify the single initial cell at depth $2^{s_0}$ and continue without a terminal bit, using $\mathcal L_s$ on $2^s\le n<2^{s+1}$. If $\sum_{s\ge s_0}2^s t_s<\infty$, the sum of all flag probabilities is $\sum_{s\ge s_0}2^s a_s<\infty$. Borel--Cantelli gives only finitely many bad flags almost surely. There are countably many such codes, and each determines at most one point by shrinking diameter. This forces pure atomicity, contradicting positive mass outside the atoms.
\end{proof}

For estimates involving $t_s$ we take the $L_s$ heaviest cells, breaking ties by increasing left endpoint. The proof with arbitrary lists will also apply to the prediction rules in Section~\ref{sec:columns}.

\section{Nearly linear lists from short cycles}\label{sec:definable}

Two Diophantine estimates enter the proof. First, for some $c_0>0$ and $\tau<\infty$ depending only on $p,r$,
\begin{equation}\label{eq:matveev}
  \|j\theta\|_{\R/\Z} \ge c_0 j^{-\tau} \qquad \text{for all } j \ge 1.
\end{equation}
Indeed, for the nearest integer $a$ to $j\theta$, the number $r^j p^{-a}-1$ is nonzero by multiplicative independence. Its absolute value is comparable to $|j\theta-a|$, since $|j\theta-a|\le1/2$. The bases have fixed heights and the exponents are $O(j)$. Matveev's real logarithm bound~\cite{Matveev2000} (in the explicit form of~\cite[Theorem~9.4]{BMS2006}) therefore gives~\eqref{eq:matveev}, adjusting the constant for the finitely many small $j$.

For $(p,r)=(2,3)$ one may use $\tau=8$ by Rhin's estimate~\cite{Rhin1987} (see also~\cite[Section~1.2]{FQQ2023}), which gives $|u_0+u_1\log 2+u_2\log 3|\ge H^{-7.616}$ for nonzero integer triples of height $H$ above an absolute threshold. For the reciprocal use $|j\theta-a|=\theta|j-a/\theta|$ and $a\asymp j$.

The second estimate is Habegger's theorem~\cite[arXiv v1, Theorem~6(i)--(ii), p.~6]{Habegger2018} with degree one. Fix a compact globally subanalytic set $X\subset\R^n$ and $\epsilon>0$. There are $c_1\ge1$ and $\eta\in(0,1]$ such that for every $\lambda\ge1/\eta$ and $T\ge1$ one can choose at most $c_1T^\epsilon$ connected sets $U\subset X$ with the following properties.
\begin{itemize}[leftmargin=2em]
\item Each $U$ is open in the nonsingular locus of a real algebraic set of dimension $\dim U$, hence is an embedded real-analytic manifold.
\item If $x\in X$ is at max-norm distance less than $c_1^{-1}T^{-\lambda}$ from a rational vector of coordinate heights at most $T$, then $\operatorname{dist}(x,U)<T^{-\eta\lambda}$ for some such $U$.
\end{itemize}
The height of a reduced rational $a/b$ is $\max(|a|,|b|)$. Habegger's distance truncated at one agrees with ordinary distance whenever the truncated value is below one. The order of choices matters here: we fix $X$ independently of $B$ and the first row, then choose $\lambda$ after $\eta$ is known (the induction below remains valid even if $c_1$ also depends on $\lambda$, since $\lambda$ is fixed before $B$).

\subsection{Constancy on real-algebraic pieces}

\begin{lemma}\label{lem:alg-patch}
Let $U$ be a connected open subset of the nonsingular locus of a real algebraic set, and let $v_1,\dots,v_h$ be rational functions without poles on $U$ such that $v_1 \equiv 0$ and $\sum_{i=1}^h \sigma_i p^{v_i} = 0$ on $U$ for fixed signs $\sigma_i \in \{-1,1\}$. If $y^* \in U$ satisfies $\sum_{i \in J} \sigma_i p^{v_i(y^*)} \ne 0$ for every nonempty proper subset $J \subsetneq \{1,\dots,h\}$, then every $v_i$ is constant on a neighborhood of $y^*$ in $U$.
\end{lemma}

\begin{proof}
If $\dim U=0$ there is nothing to prove. Otherwise choose a linear projection onto $\dim U$ coordinates whose differential on $U$ at $y^*$ has full rank. In the resulting local coordinates $w$, the inverse is analytic by the implicit function theorem. It is also algebraic locally. Indeed the defining polynomial equations in the remaining coordinates have nonsingular Jacobian, so in small boxes their common zero set is the graph of the inverse. This analytic graph is semialgebraic. The same argument applies after restricting $w$ to a line.

If some $v_i$ varies near $y^*$, choose a direction $\xi$ where the first nonconstant homogeneous Taylor term of that function is nonzero. Along $w(s)=w^*+s\xi$ the $v_i$ are one-variable algebraic analytic germs at $s=0$, with at least one nonconstant.

We use a simple independence fact. Exponentials of algebraic analytic germs $f_i$ with pairwise nonconstant differences are linearly independent over the field of algebraic meromorphic germs. In a shortest nontrivial relation $\sum_{i=1}^m a_i\exp(f_i)=0$, necessarily $m\ge2$. Divide by $a_1\exp(f_1)$ in the meromorphic field and differentiate to obtain
\[
 \sum_{i=2}^m \bigl(b_i'+b_i(f_i-f_1)'\bigr)\exp(f_i-f_1)=0,\qquad b_i=a_i/a_1 .
\]
Implicit differentiation of a minimal polynomial in characteristic zero preserves algebraicity. Thus, after multiplication by $\exp(f_1)$, minimality forces every coefficient to vanish. In particular $b_2\exp(f_2-f_1)$ is a nonzero constant. The exponential of $f_2-f_1$ would be algebraic. At a nearby regular point, avoiding poles and zeros of $b_2$, the nonconstant difference has a local algebraic inverse. Composing with it would make $\exp z$ algebraic. Yet any polynomial identity $\sum_j P_j(z)e^{jz}=0$ extends analytically to the real line, and division by its highest exponential would force the leading nonzero polynomial to tend to zero at $+\infty$.

Grouping the exponents $(\ln p)v_i$ along the line by equivalence classes with constant pairwise differences forces each equivalence class to have zero signed sum at $s = 0$. Since no nonempty proper subsum vanishes at $y^*$, there is only one class, containing $v_1 \equiv 0$. Hence every $v_i$ is constant along the line, contradiction.
\end{proof}

\subsection{Uniform sparsity of short approximate additive relations}

\begin{lemma}\label{lem:sparsity}
Fix an integer $H \ge 2$ and $\epsilon > 0$. There exist strictly increasing positive exponents $M_1 < M_2 < \dots < M_H$, depending only on $(p, r, H, \epsilon)$, such that for every $2 \le h \le H$, every sign pattern $\sigma \in \{-1,1\}^h$, and every fixed anchor index $0 \le b_1 < B$, at most $O(B^\epsilon)$ ordered tuples $(b_2,\dots,b_h)$ of distinct indices in $\{0,\dots,B-1\} \setminus \{b_1\}$ satisfy
\begin{equation}\label{eq:short-rel}
  \left|\sum_{i=1}^h \sigma_i u_{b_i}\right| \le B^{-M_h}, \qquad
  \left|\sum_{i \in J} \sigma_i u_{b_i}\right| > B^{-M_{|J|}}
  \quad (\varnothing \ne J \subsetneq \{1,\dots,h\}),
\end{equation}
with implicit constant uniform in $B$ and $b_1$.
\end{lemma}

\begin{proof}
Set $M_1 = 1$, and proceed by induction on $h \ge 2$. If all $\sigma_i$ have the same sign, then $|\sum \sigma_i u_{b_i}| \ge h > B^{-M_h}$ gives zero tuples automatically. Assume the signs are mixed, and fix a large integer $C > 4 + 2\theta$. Let $\widetilde{X}$ be the compact set of tuples $(t, x_2,\dots,x_h, z_2,\dots,z_h, v_2,\dots,v_h) \in [0,1] \times [-C,C]^{2(h-1)} \times [-2,2]^{h-1}$ satisfying
\begin{equation}\label{eq:suban-set}
  v_1 = 0, \qquad t v_i = \theta x_i - z_i \ (2 \le i \le h), \qquad \sum_{i=1}^h \sigma_i p^{v_i} = 0.
\end{equation}
Project out $(v_2,\dots,v_h)$ and call the resulting set $X$. Only restricted analytic functions on compact boxes occur, so $\widetilde X$ is compact and definable in $\R_{\mathrm{an}}$. Hence $X$ is compact and globally subanalytic. The parameters $(p,r,h,\sigma,C)$ determine $X$ independently of $B$ and $b_1$.

For a nonempty $X$ take $c_1,\eta$ from Habegger's theorem for $(X,\epsilon)$. Choose $\lambda\ge1/\eta$ with $\eta\lambda>3+\max(\tau,M_{h-1})$. Take $M_h>M_{h-1}+1$ larger than all these $\lambda$ over the finitely many sign patterns with nonempty projection.

Given a tuple $(b_1,\dots,b_h)$ satisfying~\eqref{eq:short-rel}, form the rational vector $q = (t, x_2,\dots,x_h, z_2,\dots,z_h)$ with
\[
  t = B^{-1}, \qquad x_i = \frac{b_i - b_1}{B}, \qquad z_i = \frac{\lfloor b_i\theta \rfloor - \lfloor b_1\theta \rfloor}{B}.
\]
All coordinate heights are at most $T=CB$, and $v_i=(\theta x_i-z_i)/t=\{b_i\theta\}-\{b_1\theta\}\in(-1,1)$. Division by $u_{b_1}\in[1,p)$ gives $|\sum_i\sigma_i p^{v_i}|\le B^{-M_h}$. The derivative of $p^v$ on $[-2,2]$ is at least $p^{-2}\ln p$. Changing $v_2$ alone by $O(B^{-M_h})$ therefore gives an exact zero for large $B$. This shifts $z_2$ by $O(B^{-1-M_h})$, well inside the box since $|z_2|\le\theta+1$ before perturbation. The resulting point $x^{\rm pert}$ belongs to $X$. In particular an empty projection already rules out such tuples. Otherwise
\[
 \|x^{\rm pert}-q\|_\infty=O(B^{-1-M_h})<c_1^{-1}T^{-\lambda}.
\]

Habegger's theorem supplies a point $y^*$ in one of $O(B^\epsilon)$ connected pieces $U\subset X$ with $\|y^*-x^{\rm pert}\|_\infty<T^{-\eta\lambda}$. Since $M_h>\lambda\ge\eta\lambda>3$, we have $t(y^*)>1/(2B)$ for large $B$. On $U\cap\{t>0\}$ the defining equations uniquely recover the rational functions $v_i(y)=(\theta x_i-z_i)/t$. Subtracting their original values and using $|v_i|\le1$ gives
\[
 |v_i(y^*)-v_i|=O(B^{1-\eta\lambda}).
\]
Every nonempty proper subsum at the original tuple has absolute value greater than $p^{-1}B^{-M_{h-1}}$ after normalization. The displayed error is $o(B^{-M_{h-1}})$, so these subsums remain nonzero at $y^*$.

Apply Lemma~\ref{lem:alg-patch} to the connected component of $U\cap\{t>0\}$ containing $y^*$. Each $v_i$ is locally constant there, say $v_i=v_i^*$ near $y^*$. The linear functions $\theta x_i-z_i-v_i^*t$ vanish on this neighborhood and are analytic on all of $U$. By connectedness they vanish identically on $U$, including at points where $t=0$.

Consequently, any two tuples $(b_2,\dots,b_h)$ and $(b'_2,\dots,b'_h)$ with the same anchor $b_1$ associated to the same block $U$ satisfy $|\{b_i\theta\} - \{b'_i\theta\}| = O(B^{1-\eta\lambda})$ for every $i \ge 2$. If the two tuples differ at some coordinate $i$, then~\eqref{eq:matveev} yields $|\{b_i\theta\} - \{b'_i\theta\}| \ge \|(b_i - b'_i)\theta\|_{\R/\Z} \ge c_0 B^{-\tau}$, impossible for large $B$ because $\eta\lambda - 1 > \tau$. Hence each of the $O(B^\epsilon)$ blocks accounts for at most one tuple.
\end{proof}

\subsection{Short-cycle coloring and proof of Theorem~\ref{thm:main-renyi}}

\begin{proof}[Proof of Theorem~\ref{thm:main-renyi}]
Given $0 < \alpha < 1$, choose an integer $d \ge 2$ and $\epsilon > 0$ such that $\epsilon + \alpha(1 + 1/d) < 1$. Apply Lemma~\ref{lem:sparsity} with $H = 2d$ to obtain exponents $M_1 < \dots < M_{2d}$, and fix $D = D(p,r,\alpha) > M_{2d}$. Put $L_s = \lfloor B^\alpha \rfloor$ and $m_s = \lceil D s / \log_2 p \rceil$, so $\delta_s = p^{-m_s} \le 2^{-Ds} < B^{-D}$.

Form a conflict graph on $\{0,\dots,B-1\}$ by placing an edge between every pair of distinct indices appearing together in any tuple satisfying~\eqref{eq:short-rel} for some $2 \le h \le 2d$ and $\sigma \in \{-1,1\}^h$. Since permuting any vertex to first position preserves~\eqref{eq:short-rel}, every vertex has degree $O(B^\epsilon)$, so greedy coloring partitions $\{0,\dots,B-1\}$ into $O(B^\epsilon)$ independent color classes. Within a single color class, no nonempty signed sum of at most $2d$ distinct labels $u_b$ can have absolute value $\le B^{-M_{2d}}$. Indeed, otherwise an inclusion-minimal nonempty subset $I_0$ with $|\sum_{b \in I_0} \sigma_b u_b| \le B^{-M_{|I_0|}}$ has $|I_0| \ge 2$ (as $u_b \ge 1 > B^{-1} = B^{-M_1}$), hence satisfies~\eqref{eq:short-rel} and induces a conflict edge.

Fix any list of at most $L_s$ cells, padding it if necessary, and any $c\in[p^{-3},p^{-2}]$. For each row admitting~\eqref{eq:cell-approx}, choose one witnessing ordered pair and one wrap. Thus a row gives precisely one edge, even if there are several possible witnesses.
Partition the passing rows $b$ by their color class ($O(B^\epsilon)$ classes) and wrap value $w \in \{0,1\}$. In each class, form a bipartite graph on two copies of $\mathcal{L}_s$ by connecting $x_{\mathrm{cell}}$ to $y_{\mathrm{cell}}$ with edge label $b$ (at most one edge per row $b$). Along any cycle of length $2k \le 2d$ (including a parallel pair at $2k=2$), the alternating sum of $x_{\mathrm{cell}} + w - y_{\mathrm{cell}}$ cancels identically, leaving
\[
  \left|\sum_{j=1}^k (u_{b_j} - u_{b'_j})\right| \le \frac{4k\delta_s}{c} \le 4d p^3 B^{-D} < B^{-M_{2d}}
\]
for large $s$, contradicting color independence. Thus each bipartite graph is simple of girth $> 2d$ on $v = 2L_s$ vertices. Repeatedly pruning vertices of degree $< e/v$ leaves a nonempty subgraph of minimum degree $\ge e/v$ (if $e > 0$). When $e/v \ge 2$, nonbacktracking paths of length $\le d$ from a root have distinct endpoints, so $v \ge (e/v - 1)^d$ and hence $e \le 2v^{1+1/d}$. For $e/v<2$ the same bound is immediate. Summing over $2$ wraps and $O(B^\epsilon)$ colors bounds the total number of double passes by $O(B^{\epsilon + \alpha(1+1/d)}) = o(B) \le B/4$.

Take the heaviest-cell lists. The pair bound holds for these lists, so Lemma~\ref{lem:coding} yields $\sum_s 2^s t_s = \infty$. For $0<q<1$ and any probability vector sorted as $p_1\ge p_2\ge\cdots$ with top-$L$ tail $t = \sum_{i > L} p_i > 0$, every $i > L$ satisfies $p_i \le (S_q / L)^{1/q}$ where $S_q = \sum_j p_j^q$, whence $t = \sum_{i>L} p_i^q p_i^{1-q} \le S_q^{1/q} L^{-(1-q)/q}$, or equivalently
\begin{equation}\label{eq:renyi-tail}
  H_q \ge \log_2 L + \frac{q}{1-q}\log_2 t.
\end{equation}
From~\eqref{eq:tail-div}, for every $\gamma > 0$ we have $t_s \ge 2^{-(1+\gamma)s}$ infinitely often. Substituting $\log_2 L_s = \alpha s + O(1)$ and $m_s \log_2 p = Ds + O(1)$ into~\eqref{eq:renyi-tail} and letting $\gamma \downarrow 0$ proves~\eqref{eq:main-quant}, and choosing $\alpha \in (q/(1-q), 1)$ proves~\eqref{eq:main-pos}.

For the higher-rank assertion let $\boldsymbol\theta=(\log_p r_i)_{i=1}^j$ and put
\[
 K=\left\lfloor\frac{N}{4(1+\sum_i\theta_i)}\right\rfloor,\qquad B=K^j.
\]
Use all $\mathbf b\in\{0,\dots,K-1\}^j$, replacing $b\theta$ by $\mathbf b\cdot\boldsymbol\theta$ and $r^b$ by $\prod_i r_i^{b_i}$. Since $\mathbf b\cdot\boldsymbol\theta<N/4$, all the readings are forward iterates, and the number of cuts per shell is still $N$. Lemma~\ref{lem:coding} applies unchanged.

For $0<\|\mathbf m\|_\infty\le 2K$ with integral $\mathbf m$, use Matveev's bound for the fixed family of bases, omitting terms with zero coefficient. Multiplicative independence gives
\[
 \|\mathbf m\cdot\boldsymbol\theta\|_{\R/\Z}\gg K^{-\tau''}= B^{-\tau'}
\]
for finite exponents depending on the family. In~\eqref{eq:suban-set} take
\[
 \mathbf x_i=(\mathbf b^{(i)}-\mathbf b^{(1)})/B,\quad
 z_i=\frac{\lfloor\mathbf b^{(i)}\cdot\boldsymbol\theta\rfloor-
              \lfloor\mathbf b^{(1)}\cdot\boldsymbol\theta\rfloor}{B},
 \quad t v_i=\boldsymbol\theta\cdot\mathbf x_i-z_i .
\]
The box constant $C>4+2\sum_i\theta_i$ suffices for every coordinate, and the rational heights are at most $CB$. With the vector separation just proved, the argument of Lemma~\ref{lem:sparsity} and the coloring proof give the pair bound for $L_s=\lfloor B^\alpha\rfloor$, $m_s=\lceil D\log_p B\rceil$. Here $D>M_{2d}$ may depend on the entire family and on $\alpha$. As $\log_2 B=js+O(1)$, equations~\eqref{eq:tail-div} and~\eqref{eq:renyi-tail} give
\[
 \overline D_q(\mu)\ge \frac{\alpha-q/[j(1-q)]}{D}\qquad(0<q<1).
\]
For $0<q<j/(j+1)$ choose $\alpha\in(q/[j(1-q)],1)$.
\end{proof}

\begin{remark}
Adjoining products of the original generators does not increase the multiplicative rank. Moreover, the function \texttt{verify\_commuting\_packets} in the companion script counts the unordered sums $u_b+u_{b'}$ for $0\le b<b'<64$. For $(p,r)=(6,12)$ there are $1926$ values of multiplicity one and $45$ of multiplicity two. For example,
\[
 u_{43}+u_{44}=u_{47}+u_{48}=536870912/129140163 .
\]
Thus multiplicative independence alone does not give distinct uncolored pair sums.
\end{remark}

\section{An explicit bound for doubling and tripling}\label{sec:explicit}

Set $p=2$, $r=3$, $\theta=\log_2 3$, $\tau=8$ and $m_s=\lceil Ds\rceil$. Let
\[
 A_0=\{u_b:0\le b<B\},\qquad A=A_0 A_0/A_0 .
\]
For fixed nonnegative integers $k_1,k_2$, every element of $A_0^{k_1}/A_0^{k_2}$ lies in $[2^{-k_2},2^{k_1}]$, with the empty product equal to one. Its logarithm to base two has the form $j\theta-a$ with integral $j,a$ and $|j|=O(B)$. There are only $O(1)$ choices of $a$ for each $j$. Distinct logarithms with the same $j$ differ by at least one, and for different $j$ we use~\eqref{eq:matveev}. Thus each such set has size $O(B)$ and spacing $\gg B^{-\tau}$, and $B\le |A|\ll B$. For the incidence estimates take $D>2\tau=16$, so $\delta=\delta_s=2^{-m_s}=o(B^{-2\tau})$.

We adapt the common-neighbor argument of Shkredov and Zhelezov~\cite{ShkredovZhelezov2018} and the trace method of Murphy, Rudnev, Shkredov and Shteinikov~\cite[arXiv version, Section~5.3]{MRSS2019}. The incidence estimate below keeps the original slopes and columns while allowing the vertical errors introduced by rounding.

\subsection{Tolerant incidences and rounded additive energy}

\begin{lemma}\label{lem:tolerant-st}
Suppose $v$ points lie in vertical columns whose abscissae are separated by at least $w>0$, with ordinates in each column separated by at least $\delta>0$. Consider $l$ nonvertical lines. Slopes may repeat. Unequal slopes are separated by at least $w'>0$, and at each fixed slope the intercepts are separated by at least $\delta$. If $C\ge1$ and $4(C+1)\delta<ww'$, the number of point-line pairs with vertical discrepancy at most $C\delta$ is $O_C((vl)^{2/3}+v+l)$.
\end{lemma}

\begin{proof}
For a single column each line has at most $2C+1$ incidences. Otherwise, splitting ordinates within each column and intercepts within each slope into $O_C(1)$ classes by cyclic rank modulus $\lceil 10(C+1) \rceil + 1$, we may assume both vertical spacings exceed $10(C+1)\delta$. Each line is then incident to at most one point per column. For each line, snap its ordinate at a column to the incident point if one exists (moving it by $\le C\delta$), and otherwise perturb its ordinate generically by $< \delta$ to avoid all points and accidental ties. Connect consecutive column ordinates linearly. Parallel lines retain their strict vertical order (vertical gap $> 8(C+1)\delta$). For two lines of distinct slopes ($\Delta m \ge w'$), across consecutive columns ($\Delta x \ge w$) the perturbed vertical difference $\tilde\ell_2(x_k) - \tilde\ell_1(x_k)$ changes by at least $w w' - 4(C+1)\delta > 0$, hence is strictly increasing in $k$. Therefore any two paths intersect at most once (either at one vertex or inside one slab, never both).

Write $I$ for the incidence count in a subproblem. Retaining only segments along each path between consecutive incident vertices yields a simple drawing with $e \ge I - l$ edges and at most $l^2$ crossing pairs, where no vertex lies in an edge interior and adjacent edges do not cross. Deleting one edge per crossing produces a simple planar graph, so every vertex-induced subgraph satisfies $e' \le 3v' + \mathrm{cr}'$. Each crossing has four distinct endpoints. Sampling vertices independently with probability $u \in (0,1]$ yields $u^2 e \le 3uv + u^4 l^2$. If $e\le6v$ the linear terms suffice. Otherwise choosing $u = 6v/e$ gives $e = O((vl)^{2/3} + v)$, completing the proof.
\end{proof}

\begin{lemma}\label{lem:energy}
Set $S = \{\lfloor a/\delta \rfloor : a \in A\}$ and $n = |S| \asymp B$. Write $r(d)=\#\{(s,s')\in S^2:s-s'=d\}$ and $E = \sum_d r(d)^2$. Then $E \le n^{62/25 + o(1)}$, and the number of quadruples $(a_1,a_2,a_3,a_4) \in A^4$ satisfying $|(a_1 - a_2) - (a_3 - a_4)| = O(\delta)$ is $O(E)$.
\end{lemma}

\begin{proof}
Rounding is injective on $A$ for large $B$ since $\delta=o(B^{-\tau})$. For any finite nonempty $X\subset\Z$ define $r_{S+X}(y)=\#\{(s,x)\in S\times X:s+x=y\}$, with analogous notation for differences. For $t\ge1$ let $Y_t=\{y:r_{S+X}(y)\ge t\}$ and $Z=|Y_t|$. Use the points and lines
\[
 (az,\delta y)\quad(a,z\in A,\ y\in Y_t),\qquad
 \eta=z^{-1}\xi+\delta x\quad(z\in A,\ x\in X).
\]
There are $v\ll nZ$ points in columns indexed by $AA$, and $l=n|X|$ lines. The column and unequal-slope spacings are $\gg B^{-\tau}$. Each representation $y=\lfloor a/\delta\rfloor+x$ and each $z\in A$ gives an incidence with error less than $\delta$. These incidences are distinct since the line determines $z,x$ and the point then determines $a,y$. As $\delta=o(ww')$ for these spacings, Lemma~\ref{lem:tolerant-st} gives
\[
 ntZ\ll(n^2Z|X|)^{2/3}+nZ+n|X|.
\]
If $Z>0$ and the first term dominates, cubing and cancelling gives $Z\ll n|X|^2/t^3$. The second permits only bounded $t$, when $Z\le n|X|/t$ suffices. The third gives $Z\ll |X|/t$, which suffices since $t\le\min(n,|X|)$ implies $t^2\le n|X|$. Hence
\begin{equation}\label{eq:level-bound}
  |\{y:r_{S+X}(y)\ge t\}|\ll n|X|^2/t^3 .
\end{equation}
Taking $X=-S$ and summing dyadic ranges in~\eqref{eq:level-bound} gives $E_3=\sum_d r(d)^3\ll n^3\log(2n)$. For general $X$, use the first moment $n|X|$ below $\sqrt{|X|}$ and sum~\eqref{eq:level-bound} dyadically above it to get $\sum_y r_{S+X}(y)^2\ll n|X|^{3/2}$.

In the rest of this proof, $\lesssim$ absorbs factors of $\log^{O(1)}(2n)$. Pick a dyadic symmetric level set $P = \{d : \Delta_0 \le r(d) < 2\Delta_0\}$ with $P_0 = |P|$ and $E \lesssim P_0 \Delta_0^2$. Define matrices $M_{ab} = 1_P(a-b)$ and $R_{ab} = r(a-b)$ indexed by $S$. Then $R \succeq 0$ (as the Gram matrix of translates of $1_S$) and $R \ge \Delta_0 M$ entrywise. Taking absolute values in the Rayleigh quotient for $M$ gives a nonnegative unit eigenvector $v$ for its largest eigenvalue $\xi$. Testing on the constant vector gives $\xi\ge P_0\Delta_0/n$. In an orthonormal eigenbasis of $M$ each contribution to the trace is nonnegative by positivity of $R$. The contribution from $v$ gives
\[
 \tr(M^2 R)\ge \xi^2 v^\top Rv\ge \Delta_0\xi^3
 \ge P_0^3\Delta_0^4/n^3 .
\]

For $T(d,e)=|S\cap(S+d)\cap(S+e)|$, the sum $\sum_{d,e}T(d,e)^2$ counts pairs of ordered triples differing by a common translation. Counting by the translation instead gives $\sum_z r(z)^3=E_3$. Expanding the trace and applying Cauchy--Schwarz gives
\[
  \tr(M^2 R) = \sum_{d,e \in P} T(d,e) r(d-e)
  \le E_3^{1/2}\left(\sum_z r(z)^2 r_{P-P}(z)\right)^{1/2}.
\]
Applying Cauchy--Schwarz again with $r_{P-P}(z) \le P_0$ and $\sum_z r(z) r_{P-P}(z) = \sum_y r_{S+P}(y)^2 \ll n P_0^{3/2}$ yields
\[
  \sum_z r(z)^2 r_{P-P}(z) \le (P_0 E_3)^{1/2} \left(\sum_y r_{S+P}(y)^2\right)^{1/2} \lesssim n^2 P_0^{5/4},
\]
and hence $P_0^3\Delta_0^4/n^3\lesssim n^{5/2}P_0^{5/8}$. Rearranging and using $P_0\gtrsim E/\Delta_0^2$ gives
\[
 P_0^{19/8}\Delta_0^4\lesssim n^{11/2},\qquad
 E^{19/8}\lesssim n^{11/2}\Delta_0^{3/4}.
\]
Since $\Delta_0 E\lesssim P_0\Delta_0^3\le E_3\lesssim n^3$, substitution gives $E^{25/8}\lesssim n^{31/4}$, or $E\lesssim n^{62/25}$. Finally, rounding any approximate quadruple in $A^4$ gives $(s_1-s_2)-(s_3-s_4)=h$ for an integer $h$ in a fixed bounded range. For each $h$, Cauchy--Schwarz gives $\sum_j r(j)r(j+h)\le E$. Injectivity of rounding proves the last assertion.
\end{proof}

\subsection{Counting rows by pairs of cells}

\begin{proof}[Proof of Theorem~\ref{thm:explicit-23}]
First take $D>\tau=8$ and $L_s=\lfloor\sqrt B/2\rfloor$. Fix $c\in[1/8,1/4]$ and one ordered cell pair in~\eqref{eq:cell-approx}. If two witnesses $(b,w)$ and $(b',w')$ have different wraps, subtraction gives
\[
  1=|w-w'|\le c|u_b-u_{b'}|+4\delta < 1/4+4\delta ,
\]
which is impossible for large $s$ since $1\le u_b,u_{b'}<2$. With equal wraps, $c|u_b-u_{b'}|\le4\delta$ forces $b=b'$ by separation and $\delta=o(B^{-8})$. Thus each ordered pair accounts for at most one row in total. There are at most $L_s^2\le B/4$ such rows. As in the proof of Theorem~\ref{thm:main-renyi}, Lemma~\ref{lem:coding} and~\eqref{eq:renyi-tail} now give
\[
 \overline D_q(\mu)\ge \frac{1/2-q/(1-q)}{D}\qquad(0<q<1).
\]
Letting $D\downarrow8$ gives the middle term of~\eqref{eq:explicit-23}.

Now take $D>16$, $0<\epsilon<1/1050$ and $K=\lceil B^{1/2+\epsilon}\rceil$. Suppose along an unbounded sequence of scales that a fixed positive proportion of the rows satisfy~\eqref{eq:cell-approx} with at most $K$ endpoints on each side and a common $c$ at each scale. Choose one witnessing pair and wrap per such row. Keep a fixed wrap $w$ retaining $\gg B$ rows. In the bipartite graph write $y=x_{\rm cell}+w$ for the left vertex and $x=y_{\rm cell}$ for the right vertex. Each edge has its own label $h=u_b$ and satisfies $|y-x-ch|\le2\delta$.

On each side put the vertices into half-open bins of width $w_{\rm bin}=c_2B^{-\tau}$. With $c_2>0$ sufficiently small there is at most one edge per pair of bins, since two labels would satisfy $c|h-h'|\le2w_{\rm bin}+4\delta$, contrary to separation. Keeping one parity of bin indices on each side retains at least a quarter of the edges for some choice of parities. The surviving bins on either side are separated by at least $w_{\rm bin}$. Select one vertex independently and uniformly from each occupied bin. For bin sizes $m_i,n_j$, Cauchy--Schwarz bounds the expected number of surviving edges below by
\[
  \sum_{(i,j)\text{ occupied}} (m_i n_j)^{-1}
  \ge \frac{(\#\text{occupied})^2}{\sum_{(i,j)\text{ occupied}} m_i n_j} \gg \frac{B^2}{K^2}.
\]
Fix a selection attaining $e \gg B^2/K^2$ edges. The surviving vertices are $w_{\mathrm{bin}}$-separated within each side, and all $e$ edge labels $h \in A_0$ are distinct.

Since $\epsilon < 1/1050$, $e/K \gg B^{1/2-3\epsilon} \to \infty$. By Cauchy--Schwarz there are $\gg e^2/K$ ordered triples $(y, x_1, x_2)$ where $y$ is a common neighbor of distinct right vertices $x_1 \ne x_2$. Discarding pairs $(x_1, x_2)$ with fewer than $c_3 e^2/K^3$ common neighbors ($c_3$ small) retains $\gg e^2/K$ triples. As $e^2/K^3\gg B^{1/2-7\epsilon}\to\infty$, excluding the original neighbor later still leaves $\gg e^2/K^3$ choices. Record the exact ratio $v = h_2/h_1$ of the edge labels $(h_1, h_2) \in A_0^2$ of each triple.

We claim that at most $O(K^4\log(2K))$ ordered pairs of retained triples have the same ratio $v$. For two such triples use
\[
 \lambda=h'_1/h_1=h'_2/h_2\in A_0/A_0\subset(1/2,2)
\]
and round $y'-\lambda y$ to the nearest $b_0\in\delta\Z$, rounding ties down. The three ordered points
\[
 (y,y'),\quad (x_1,x'_1),\quad (x_2,x'_2)
\]
lie within vertical error $7\delta$ of $\eta=\lambda\xi+b_0$. Indeed, $|(y'-x'_i)-\lambda(y-x_i)|\le 2(1+\lambda)\delta$ for $i=1,2$. The three ordered points recover both triples.

Use only the finite set of distinct lines arising from these pairs. On each of the two Cartesian squares of the vertex sets, write $l_\gamma$ for the incidence count of line $\gamma$ with tolerance $7\delta$. There are at most $K^2$ points, column spacing at least $w_{\rm bin}$ and unequal-slope spacing $\gg B^{-\tau}$. The vertical spacing gives $l_\gamma\le K$. If $L_t$ lines have $l_\gamma\ge t$, Lemma~\ref{lem:tolerant-st} gives
\[
 tL_t\ll(K^2 L_t)^{2/3}+K^2+L_t .
\]
For $t$ above a fixed constant, absorption gives $L_t\ll K^4/t^3+K^2/t$. For bounded counts the total contribution to the cube sum is $\ll BK^2\le K^4$, since there are $O(B)$ slopes and only $O(1)$ intercepts per point and slope. Dyadic summation up to $K$ gives $\sum_\gamma l_\gamma^3\ll K^4\log(2K)$ on either grid. H\"older's inequality bounds the number of pairs by
\[
 \sum_\gamma l_{\gamma,\mathrm{left}}\,l_{\gamma,\mathrm{right}}^2
 \le \left(\sum_\gamma l_{\gamma,\mathrm{left}}^3\right)^{1/3}
     \left(\sum_\gamma l_{\gamma,\mathrm{right}}^3\right)^{2/3}
 \ll K^4\log(2K).
\]

By Cauchy--Schwarz, the number of distinct ratios $v$ is $\gg e^4/(K^6 \log(2K))$. Fix one representative triple $T_v = (y, x_1, x_2)$ with labels $(h_1, h_2)$ for each $v$. For any other common neighbor $\tilde y$ with labels $\tilde h_1,\tilde h_2$, subtract the two edge approximations at each neighbor. Both $c(h_1-h_2)$ and $c(\tilde h_1-\tilde h_2)$ equal $x_2-x_1+O(\delta)$. Since $ch_1\ge1/8$,
\[
  1 - v = \frac{\tilde{h}_1}{h_1} - \frac{\tilde{h}_2}{h_1} + O(\delta).
\]
Multiplying by any $a \in A_0$ yields an approximate quadruple $(a, av, a\tilde{h}_1/h_1, a\tilde{h}_2/h_1) \in A^4$. Its first two coordinates recover $a$ and $v$ (hence $T_v$ and $h_1$), and its third coordinate recovers $\tilde{h}_1$ and hence $\tilde{y}$ by uniqueness of edge labels. Consequently the number of distinct approximate quadruples in $A^4$ is
\[
  \gg \frac{B e^6}{K^9 \log(2K)} \gg \frac{B^{13}}{K^{21}\log(2K)} = B^{5/2 - 21\epsilon - o(1)}.
\]
This contradicts Lemma~\ref{lem:energy} since $5/2-21\epsilon>62/25$. Thus the pair bound holds for $L_s=\lfloor B^{1/2+\epsilon}\rfloor$. For every $0<q<1$ apply Lemma~\ref{lem:coding} and~\eqref{eq:renyi-tail} and then take $\epsilon\uparrow1/1050$ and $D\downarrow16$. Since $1/2+1/1050=263/525$, this gives the third term in~\eqref{eq:explicit-23}. It is positive for $0<q<263/788$ and equals $(263/525-1/2)/16=1/16800$ at $q=1/3$.
\end{proof}

\section{Conditional lower R\'enyi dimension bounds}\label{sec:liminf}

\begin{proof}[Proof of Corollary~\ref{cor:liminf}]
Write $b_s = h_2(a_s) + a_s \log_2 p$. By Lemma~\ref{lem:coding}(1) and the elementary bound $h_2(u) \ll_\xi u^{1-\xi}$ near $u = 0$, we have $b_s \ll_{\xi,p} t_s^{1-\xi}$ for every $0 < \xi < 1$.

If $\limsup_{m\to\infty} (\log H_m)/(\log m) = \beta > 0$ and $t_s < 2^{-(1-\beta+\gamma)s}$ eventually for some $\gamma > 0$, choose $\xi \in (0,1)$ with $(1-\xi)(1-\beta+\gamma) = 1 - \beta + \delta > 1 - \beta$. Summing~\eqref{eq:entropy-step} with $M = 2N = 2^{s+1}$ across shells gives $H_{2^S} \ll S + 2^{\max(0, \beta-\delta)S}$. For $2^{S-1}<m\le2^S$ monotonicity gives $H_m\le H_{2^S}$, so the limsup over all $m$ is at most $\max(0,\beta-\delta)<\beta$, a contradiction. Thus $t_s \ge 2^{-(1-\beta+\gamma)s}$ infinitely often, and~\eqref{eq:renyi-tail} gives part~(1) as $\gamma \downarrow 0$.

For parts~(2) and~(3), apply~\eqref{eq:entropy-step} with $M = \lceil N^a \rceil$ (reusing the same shell-$s$ list $\mathcal{L}_s$ for all cuts $N \le n < M$), taking any fixed $a > 1$ when $H_m = m^{\beta + o(1)}$, or any fixed $a > 1/\beta$ when $H_m \ge m^{\beta - o(1)}$ (using $H_N \le N\log_2 p$). In both cases $H_M - H_N - 1 \ge N^{a\beta - o(1)}$, so~\eqref{eq:entropy-step} forces $t_s^{1-\xi} \gg N^{-a(1-\beta) - o(1)}$ for \emph{every} large $s$. Because $m_{s+1} - m_s = O(1)$ and $H_q(m)$ is nondecreasing in $m$ for $0 < q < 1$, substituting into~\eqref{eq:renyi-tail} and letting $\xi \downarrow 0$ and $a \downarrow 1$ (resp.\ $a \downarrow 1/\beta$) gives parts~(2) and~(3). For the cell-mass criterion use $H_m\ge-\log_2\max_u P_m(u)$. In each positivity range choose $\alpha$ sufficiently close to one.
\end{proof}

\section*{Part II. Dyadic energy bounds for doubling and tripling}

\section{From fine-scale entropy to pinned energy}\label{sec:pinned}

From now on $(p,r)=(2,3)$. The argument uses a finite block of binary digits, as in the conditional digit method of Host~\cite{Host1995}. For related equidistribution results see Lindenstrauss~\cite{Lindenstrauss2001} and for effective entropy estimates see Bourgain, Lindenstrauss, Michel and Venkatesh~\cite{BLMV2009}. Here we obtain the required entropy on a portion of the mass by capping the heaviest cells. The size of this portion may tend to zero.

\begin{lemma}\label{lem:host-transfer}
Fix $0<\rho<1$, $0<\kappa<\rho/2$ and $C_*\in\R$. There is a depth $m_0=m_0(\rho,\kappa,C_*)$ with the following property. Let $m\ge m_0$ and suppose a probability $\nu$ on $\T$ satisfies $t\nu\le\mu$ with $t>0$ and $H_m(\nu)\ge\rho m$. Then every interval $J$ of length $1/(6\cdot2^k)$ with $0\le k\le\kappa\log_2 m+C_*$ satisfies
\begin{equation}\label{eq:host-lb}
  \mu(J) \ge c_{\rho,\kappa}\, t\, |J|.
\end{equation}
\end{lemma}

\begin{proof}
Choose $2\kappa < \rho_2 < \rho_1 < \rho$ and $0 < \gamma < (\rho - \rho_1)/8$, and set $\ell = \lfloor \log_2(\gamma m) \rfloor$, $Q = 2^\ell$. Partition the first $m$ binary digits into consecutive full blocks of length $\ell$ from the left, leaving a final suffix of length in $[2Q, 2Q + \ell - 1]$. By the chain rule from the right, some full block $a \in \{0,\dots,Q-1\}$ (preceded by $i$ bits and followed by a suffix word $z$) has conditional entropy at least $\rho_1 \ell$ given $z$, since otherwise $H_m(\nu) \le \rho_1 m + 2Q + \ell < \rho m$.

In each suffix fiber $z$ of positive mass, discard all blocks $a$ with conditional probability $p_z(a) > Q^{-\rho_2}$, retaining weights $w_z(a)$ and a subprobability $\nu' \le \nu$. Reporting the retention flag costs at most $1$ bit, retained outcomes cost at most $\ell$ bits, and discarded outcomes number at most $Q^{\rho_2}$ per fiber. Averaging over $z$ gives $\nu'(\T) \ge \rho_1 - \rho_2 - 1/\ell$, bounded strictly away from $0$ for large $m$.

Form the averaged pushforward $\omega = Q^{-1}\sum_{b=0}^{Q-1} (T_3^b T_2^i)_*\nu'$, which satisfies $t\omega \le \mu$ by joint invariance. Writing $z_*$ for the binary fraction of the suffix $z$, $T_2^i x$ lies within $4^{-Q}/Q$ of $(a+z_*)/Q$. For any $h \ne 0$ with $2$-adic valuation $v_2(h)$, the multiplicative order of $3 \bmod 2^d$ equals $2^{d-2}$ for all $d \ge 3$ (since $v_2(3^{2^j}-1) = j+2$ for $j \ge 1$), so as $b$ ranges over $\{0,\dots,Q-1\}$, each residue $j \equiv 3^b h \pmod Q$ occurs at most $4 \cdot 2^{v_2(h)}$ times. In fact the reduced modulus is $Q/\gcd(Q,h)$, and for moduli $1,2,4$ the multiplicity estimate already follows from $Q\le4\cdot 2^{v_2(h)}$. By Cauchy--Schwarz and Parseval on $\Z/Q\Z$, for each fiber $z$,
\[
  \frac{1}{Q}\sum_{b=0}^{Q-1}\left|\sum_{a=0}^{Q-1} w_z(a) e^{2\pi i a 3^b h / Q}\right|
  \le 2\cdot 2^{v_2(h)/2}\left(\sum_{a=0}^{Q-1} w_z(a)^2\right)^{1/2}
  \le 2\cdot 2^{v_2(h)/2} Q^{-\rho_2/2}.
\]
The shift $z_*$ contributes a unit-modulus phase, while the truncation error $4^{-Q}/Q$ changes $e^{2\pi i h 3^b T_2^i x}$ by at most $2\pi|h|(3/4)^Q$. Averaging over $z$ yields
\begin{equation}\label{eq:fourier-omega}
  |\widehat{\omega}(h)| \ll 2^{v_2(h)/2} Q^{-\rho_2/2} + |h|(3/4)^Q \qquad (h \ne 0).
\end{equation}

For an interval $J$ of length $2u = 1/(6 \cdot 2^k)$, let $\phi$ be the unit-height tent function supported on $J$. It is the translate of the convolution of two interval indicators of length $u$, divided by $u$. Thus $\int\phi\,d\lambda_{\T}=u$ and $|\widehat{\phi}(h)| \le \min(u, 1/(uh^2))$ for $h \ne 0$. Since $\sum_{1 \le h \le H} 2^{v_2(h)/2} \ll H$, splitting at $1/u$ shows $\sum_{h \ne 0} 2^{v_2(h)/2}|\widehat{\phi}(h)| = O(1)$, while $\sum_{1 \le h \le Q} h\min(u, 1/(uh^2)) \ll u^{-1}\log Q \ll Q^\kappa \log Q \ll Q$ (as $\kappa < 1/2$). Summing~\eqref{eq:fourier-omega} for $0 < |h| \le Q$ and bounding $|h| > Q$ trivially by $\sum_{|h|>Q} 1/(uh^2) \ll 1/(uQ)$ gives
\[
  \left|\int \phi\,d\omega - u\,\nu'(\T)\right|
  \ll Q^{-\rho_2/2} + Q(3/4)^Q + \frac{1}{uQ} = o(u),
\]
because $Q \asymp m$ and $u \gg Q^{-\kappa}$ with $2\kappa < \rho_2 < 1$. In particular $1/(uQ)=o(u)$ since $\kappa<1/2$. Hence $\mu(J) \ge t\omega(J) \ge t\int \phi\,d\omega \ge c_{\rho,\kappa}\, t\, |J|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:energy}(1)]
Fix $l\ge0$ and $\psi\in V_l$ with $\Delta\ne0$. Use $\rho,\kappa,C_*$ as in Lemma~\ref{lem:host-transfer}. Let $t$ be the mass missed by the $L$ heaviest dyadic cells of depth $m$ with $\log_2 L\ge\rho m$. For $t>0$ cap the mass of each cell $I$ at $t/L$, preserving its conditional distribution. The retained mass is at least $t$. Indeed, this follows from the cap if at least $L$ cells reach it, and otherwise the entire tail is retained. Normalizing gives a probability $\nu$ with $t\nu\le\mu$ and maximum cell mass at most $1/L$, so $H_m(\nu)\ge\log_2 L\ge\rho m$.

For $0\le k\le\kappa\log_2 m+C_*$, the square $(g-g\circ T_3)^2$ for $g\in V_k$ is constant on the cells of length $1/(6\cdot 2^k)$. Applying~\eqref{eq:host-lb} to these cells gives $E(g)\ge c_{\rho,\kappa}\,t\,E_{\lambda_{\T}}(g)$, where the subscript denotes energy with respect to Haar measure. For $t=0$ this inequality is immediate.

To bound Haar energy, choose a depth-$(k+1)$ cell $I$ on which $|g|$ equals $\|g\|_\infty$ and set $f=1_I-1_{I+1/2}$. The adjoint of composition with $T_3$ on $L^2(\lambda_{\T})$ is $Ph(x)=\frac13\sum_{a=0}^2h((x+a)/3)$. The counts of equally spaced lattice points in the two half-open intervals of equal length differ by at most one. Hence $\|P^jf\|_\infty\le3^{-j}$ and $\|P^jf\|_1\le 2|I|$, so
\[
 \|P^jf\|_2^2\le 2|I|3^{-j},\qquad
 h=\sum_{j\ge0}P^jf,\qquad \|h\|_2\ll\sqrt{|I|}.
\]
The series converges in $L^2$ and $h-Ph=f$. By antisymmetry and Cauchy--Schwarz,
\[
 2|I|\|g\|_\infty=|\langle f,g\rangle|
 =|\langle h,g-g\circ T_3\rangle|
 \ll \sqrt{|I|}\, E_{\lambda_{\T}}(g)^{1/2}.
\]
This gives $E_{\lambda_{\T}}(g)\gg 2^{-k}\|g\|_\infty^2$. Every admissible field satisfies $1\le\|g\|_\infty\|\psi\|_\infty$, so after reducing the constant we have
\begin{equation}\label{eq:finite-transfer}
  C_k(\psi) \ge \frac{c_{\rho,\kappa}\, 2^{-k}}{\|\psi\|_\infty^2}\, t \qquad (l \le k \le \kappa\log_2 m + C_*,\ 2\kappa < \rho).
\end{equation}

Now choose $2\kappa<\rho<\rho'<1/2$, $m=\lfloor s/10\rfloor$ and $L=\lfloor 2^{\rho' m}\rfloor$. Then $\log_2 L\ge\rho m$ for large $s$. Dirichlet's pigeonhole argument gives a reduced fraction $a/b_0$ with $1\le b_0\le B$ and $|b_0\theta-a|\le1/B$. By~\eqref{eq:matveev} with $\tau=8$, $b_0\gg B^{1/8}$. In each block of $b_0$ consecutive phases $\{b\theta\}$ the points lie within $1/B$ of a translated grid of mesh $1/b_0$, one point for each grid site. Cover the final partial block by one full block. The number of blocks is at most $2B/b_0$, so any interval of length $h$ captures a fraction $O(h+1/b_0)$ of the rows.

The map $v\mapsto c2^v$ on $[0,1]$ has uniformly bounded inverse derivative for $1/8\le c\le1/4$. Thus each ordered cell pair in~\eqref{eq:cell-approx}, allowing both wraps, captures a fraction $O(2^{-m}+B^{-1/8})=O(2^{-m})$. Multiplying by $L^2$ gives $o(1)$, proving the pair bound. Lemma~\ref{lem:coding} gives $\sum_s 2^s t_s=\infty$ for this choice of lists. Since $k_s=\lfloor\kappa\log_2 s\rfloor$ satisfies the upper cutoff in~\eqref{eq:finite-transfer} for a sufficiently large fixed $C_*$, we have $t_s\ll_\psi 2^{k_s} C_{k_s}(\psi)$ with the other parameters fixed. This proves~\eqref{eq:pinned-energy}.

Nesting $V_k\subset V_{k+1}$ makes the minima nonincreasing. A zero minimum would persist, contradicting~\eqref{eq:pinned-energy}. If $C_k(\psi)\le 2^{-2^{Ak}}$ eventually for some $A>4$, choose $1/A<\kappa<1/4$. Then $2^{A k_s}\gg s^{A\kappa}$ with $A\kappa>1$, forcing the series in~\eqref{eq:pinned-energy} to converge.
\end{proof}

\section{Calibrated fields and the forecast energy}\label{sec:columns}

\begin{proof}[Proof of Theorem~\ref{thm:energy}(2)]
\emph{Prediction from a suffix.}
Fix $0<c<\alpha<1$ and let $D=D(2,3,\alpha)$ be the constant supplied by the list construction in Section~\ref{sec:definable}. Write $k=\lfloor cs\rfloor$ and $m=\lceil Ds\rceil$. For $g\in V_k$ write
\[
 g(x)=(-1)^{\lfloor2x\rfloor}f(\lfloor 2^k T_2x\rfloor).
\]
Predict the first sign from the following $k$ bits by $\sgn f$, taking $\sgn(0)=1$. A wrong prediction implies $g(x)\le0$, so its loss $\ell_*(g(x))$ is one, where $\ell_*(z)=\min(1,|1-z|)$ is $1$-Lipschitz.

Choose $0<\varepsilon<1/2$ so that $c+Dh_2(\varepsilon)<\alpha$. The last $k$ bits and the set of mistakes at the first $m-k$ positions reconstruct a word backwards, flipping the predicted bit precisely at those positions. The number of length-$m$ words with at most $\varepsilon(m-k)$ mistakes is therefore at most
\[
  2^k \sum_{j \le \varepsilon(m-k)} \binom{m-k}{j} \le 2^{k + (m-k)h_2(\varepsilon)} \le B^\alpha
\]
for large $s$, because $\log_2 B=s+O(1)$. The binomial inequality follows by weighting each allowed mistake pattern by its Bernoulli probability with parameter $\varepsilon$, which is at least $2^{-(m-k)h_2(\varepsilon)}$. Use the corresponding depth-$m$ cells as the list $\mathcal L_s$.

\emph{A simultaneous test for all cuts.}
For a single $x$ consider the rectangle of commuting iterates and set
\[
 \begin{aligned}
 U_s(g,x)&=\frac1N\sum_{a=0}^{3N}\ell_*(g(T_2^a x)),\\
 V_s(g,x)&=\frac1N\sum_{a=0}^{3N}
      \max_{0\le b<B}|g(T_2^a T_3^b x)-g(T_2^a x)|^2.
 \end{aligned}
\]
Here $V_s(g,x)$ denotes the sum of the column maxima divided by $N$. For each $N\le n<2N$ and fixed $0\le j<m-k$, the indices $a=n-2-\lfloor b\theta\rfloor+j$ lie in $[0,3N]$ for large $s$ and are distinct as $b$ varies, since $\theta>1$. The Lipschitz bound and Cauchy--Schwarz give
\[
 \frac1B\sum_{b<B}\ell_*(g(T_2^j Y_{n,b}(x)))
 \le \frac NB U_s(g,x)+\left(\frac NB V_s(g,x)\right)^{1/2}
 \le C_0(U_s(g,x)+\sqrt{V_s(g,x)})
\]
with an absolute $C_0$, since $B\asymp N$. Average over $j$. Each row missing $\mathcal L_s$ has average loss greater than $\varepsilon$. If the right side is less than $3\varepsilon/8$, then $x\notin F_{s,n}$ simultaneously for every $N\le n<2N$.

Telescoping along $b$ for each $a$ bounds the squared maximum by $B$ times the sum of the squared increments. Joint invariance and $(3N+1)/N\le4$ give
\begin{equation}\label{eq:rect-energy}
  \int_{\T} V_s(g,x)\,d\mu(x) \le 4 B^2 E(g),
\end{equation}
For sign fields the squared maximum is either zero or four. In the latter case a sign change requires at least one squared step of size four. The factor $B$ in the telescoping estimate can then be omitted, improving the upper bound in~\eqref{eq:rect-energy} to $4B E(g)$.

\emph{Passage to almost sure convergence.}
Suppose that $g_k\to1$ almost surely. Then $Z_j=\sup_{k\ge j}\ell_*(g_k)$ decreases to zero almost surely and is bounded by one. For $u>0$ we use
\[
 \mu\left\{\sup_{L\ge1}\frac1L\sum_{a=0}^{L-1} Z_j(T_2^a x)>u\right\}
 \le \frac1u\int Z_j\,d\mu .
\]
Indeed, mark starts $0\le r<R$ where some average of length at most $M$ exceeds $u$. Take a witnessing interval at the first marked start, jump to its end, and repeat from the next uncovered marked start. The disjoint intervals cover all marked starts and lie in $[0,R+M)$. Thus the marked count is bounded by $u^{-1}\sum_{a<R+M}Z_j(T_2^a x)$. Integrate using $T_2$-invariance and divide by $R$. First let $R\to\infty$ for fixed $M$, then let $M\to\infty$.

The maximal averages decrease with $j$, and the right side tends to zero. Taking positive rational $u$ shows that the maximal averages tend to zero almost surely. Since $(3N+1)/N\le4$, this gives $U_s(g_{\lfloor cs\rfloor},x)\to0$ almost surely.

Put $d=2$ for general fields and $d=1$ for sign fields. If $\sum_s 2^{ds} E(g_{\lfloor cs\rfloor})<\infty$, then~\eqref{eq:rect-energy} and its sign version give $V_s(g_{\lfloor cs\rfloor},x)\to0$ almost surely by summability of the integrals. Almost every point would pass all cuts in every sufficiently late shell. The infinite code in Lemma~\ref{lem:coding} would force pure atomicity, contradicting atomlessness. For a prescribed $\zeta>d$, choose $d/\zeta<c<\alpha<1$ and use the preceding argument with these parameters. Each $k=\lfloor cs\rfloor$ occurs at most $\lceil1/c\rceil+1$ times, and $2^{ds}\le 2^{d/c}2^{dk/c}\le 2^{d/c}2^{\zeta k}$. This proves the asserted weighted divergence.

\emph{Reverse forecasts.}
For the binary expansion terminating at dyadic rationals, use $S,f_k,g_k^{\rm f}$ from the introduction. By $T_2$-invariance the differences $H_{k+1}-H_k=H(D_1\mid D_2,\dots,D_{k+1})$ decrease to the entropy rate. At rate zero, $1-z^2\le2h_2((1+z)/2)$ for $|z|\le1$ gives
\[
 \int |S-f_k|^2\,d\mu=\int(1-f_k^2)\,d\mu\longrightarrow0 .
\]
Bounded martingale convergence for the increasing suffix information yields $f_k\to S$ almost surely. Thus $g_k^{\rm f}\to1$ and $S\sgn(f_k)\to1$ almost surely. For an atomless law the preceding divergence conclusions apply. The atomlessness condition matters here. For $\delta_0$ the forecasts equal one on the support and have zero energy.

\emph{The unweighted bound.}
We use only joint invariance. Fix $J\ge1$ and set
\[
 X=\lfloor 2^Jx\rfloor,\quad Y=\lfloor 2^JT_3x\rfloor,\quad
 e=\lfloor 3\{2^Jx\}\rfloor\in\{0,1,2\}.
\]
Then $Y\equiv3X+e\pmod{2^J}$ and $X,Y$ have the same law. Read the words from least to most significant bit. With $e$ fixed, the residues modulo $2^k$ correspond bijectively since $3$ is odd. At each pair of corresponding prefixes the next child signs differ by a fixed factor $\sigma\in\{-1,1\}$.

At step $k+1$, $0\le k<J$, let $P$ be the source child law given its prefix alone and $Q$ the target child law given its prefix alone, pulled back by this permutation. Let $R$ be the source child law given its prefix and $e$. Its permuted image is the target child law given the target prefix and $e$. Binary Pinsker in nats gives
\[
 \|P-Q\|_1^2\le 2\|P-R\|_1^2+2\|R-Q\|_1^2
 \le 4\bigl(\KL(R\|P)+\KL(R\|Q)\bigr).
\]
Indeed, binary relative entropy has second derivative $1/(t(1-t))\ge4$ in its first parameter, with the endpoint cases obtained by limits.

For a binary law $P$ let $\beta(P)=P(+1)-P(-1)$. Then $\|P-Q\|_1=|\beta(P)-\beta(Q)|$. If the source child has sign $s$, the target sign is $\sigma s$, and the original target bias is $\sigma\beta(Q)$. Thus the two fields evaluated at the actual children are $s\beta(P)$ and $s\beta(Q)$. These are $g_k^{\rm f}$ at $T_2^{J-k-1}x$ and $T_3T_2^{J-k-1}x$, respectively. Hence the expected squared distance on the left equals $E(g_k^{\rm f})$ by invariance.

Relative entropy is unchanged under a common permutation. The chain rule for mutual information, in nats, now gives
\[
 \sum_{k=0}^{J-1}E(g_k^{\rm f})\le 4\bigl(I(X;e)+I(Y;e)\bigr)\le 8\ln3 .
\]
Let $J\to\infty$. For a pin $\psi=S F(D_2,\ldots,D_{l+1})$ of nonzero imbalance and $k\ge l$, conditioning yields
\[
 \int g_k^{\rm f}\psi\,d\mu=\int f_k F\,d\mu=\int S F\,d\mu=\Delta .
\]
For any minimizer $h_k$, the direction $g_k^{\rm f}-\Delta h_k$ has zero pin. Vanishing of the first variation along this direction gives~\eqref{eq:decomp} and therefore the unweighted upper bound for the minima.
\end{proof}

\begin{remark}
Even at zero entropy for an atomless law, the residual energy in~\eqref{eq:decomp} may account for the weighted divergence. To transfer the threshold $\zeta>2$ to $C_k(\psi)$ it would suffice, for example, that $\Delta h_k\to1$ almost surely. The pin constraint alone gives no such conclusion.
\end{remark}

\section{An atomic law with absolutely continuous, nearly invariant horizons}\label{sec:counterexample}

\begin{proof}[Proof of Theorem~\ref{thm:energy}(3)]
For $j \ge 1$, put $d_j = 6^j + 1$, let $\sigma_j$ be the uniform probability measure on $\{a/d_j : 1 \le a \le 6^j\}$, and define
\begin{equation}\label{eq:mu-star}
  \mu_* = \frac{1}{2}\delta_0 + \sum_{j \ge 1} \frac{1}{2j(j+1)}\sigma_j.
\end{equation}
Since $\gcd(d_j,6)=1$, doubling and tripling permute the nonzero residues modulo $d_j$. Thus each $\sigma_j$ is invariant and omits zero. Symmetry under $x\mapsto1-x$ and oddness of $d_j$ give zero imbalance on that grid for $\psi=1_{[0,1/2)}-1_{[1/2,1)}$. The atom at zero therefore gives $\int\psi\,d\mu_*=1/2$.

For $j\ge h$ put $D=6^h$, $a_0=6^{j-h}$. Multiplication of $[u/D,(u+1)/D)$ by $d_j$ gives
\[
 [ua_0+u/D,\ (u+1)a_0+(u+1)/D).
\]
Among the integers from $1$ through $6^j$, the dilated interval contains exactly $ua_0+1,\dots,(u+1)a_0$. In the first cell we omit zero, and the last cell excludes $6^j+1$ by its open right endpoint. Thus every cell has $\sigma_j$-mass $6^{-h}$. Summing the tail shows that $\mu_*$ has full support and agrees on the $6^h$-grid algebra with
\begin{equation}\label{eq:rho-h}
  \rho_h = \frac{1}{2}\delta_0 + \sum_{1 \le j < h} \frac{1}{2j(j+1)}\sigma_j + \frac{1}{2h}\lambda_{\T}.
\end{equation}
The tables are projectively consistent, meaning that summing the masses of the finer cells within each coarser cell gives exactly its prescribed mass. Each finite family of mixed dyadic and triadic cells and their pullbacks under finitely many iterates is resolved at some horizon, since all boundary denominators have prime factors only in $\{2,3\}$.

Let $\eta_h$ be uniform on $[0, 6^{-4h}]$, and define the absolutely continuous probability measure
\[
  \nu_h = \rho_h * \left(\frac{1}{h^2}\sum_{a,b=0}^{h-1} (T_2^a T_3^b)_*\eta_h\right).
\]
Every shift in the kernel is between zero and $6^{h-1}6^{-4h}=6^{-3h-1}$. For $1\le j<h$ coprimality gives distance at least $1/(d_j6^h)>6^{-2h}$ from a retained grid point to the next right cell boundary. For zero that distance is $6^{-h}$. Thus the shifts leave every retained atom in its original cell, and the Haar term is unchanged. It follows that $\nu_h$ agrees with $\mu_*$ on the whole $6^h$-grid algebra. This transfers exactly the stated commuting identities at horizon $h$.

Each $T_i$ is a circle endomorphism preserving $\rho_h$. Acting by $T_i$ on the kernel shifts one index of the averaging square by one. After cancellation the difference is an entering boundary row minus a departing row (or two columns), each of mass $1/h$. Testing on any Borel set after convolution with $\rho_h$ gives the claimed bound $1/h$.

Let $W_m$ be the depth-$m$ dyadic word under $\mu_*$, and $J$ the mixture index in~\eqref{eq:mu-star}, with $J=0$ for the atom. Since $\sum_{j\ge1}j^{-2}\log(j+1)<\infty$, we have $H(J)<\infty$ and
\[
 H(W_m\mid J)\le H_m\le H(W_m\mid J)+H(J).
\]
The conditional entropy at $j\ge1$ is at most $\min(m,j\log_2 6)$, and equals $j\log_2 6$ when $6^j+1\le2^m$ by separation. The latter indices contribute a harmonic sum of order $\log(m+1)$, and the remaining tail is $O(m\sum_{j\gg m}j^{-2})=O(1)$. This proves the Shannon estimate. At $h=m$ each dyadic cell is a union of $6^m$-grid cells. By~\eqref{eq:rho-h}, $P_m(u)\ge 2^{-m}/(2m)$, so for $0<q<1$,
\[
 m-\frac{q}{1-q}\log_2(2m)\le H_q(m)\le m .
\]
Thus $D_q(\mu_*)=1$ throughout this range.

Finally put $M=2^k$ and take
\[
 g=1_{[0,1/(2M))}-1_{[1/2,\,1/2+1/(2M))}\in V_k .
\]
Its pin $P=\int g\psi\,d\mu_*$ is the mass of the two cells, at least $1/2$. The atom at zero has zero energy. Grids with $d_j\le M$ avoid both cells, since the smallest positive point is $1/d_j$ and the first point above $1/2$ is $1/2+1/(2d_j)$. For $d_j>M$ the combined mass of the two cells under $\sigma_j$ is $O(1/M)$ by counting. By invariance, $E_{\sigma_j}(g)\le4\int g^2\,d\sigma_j$ on every grid. The indices with $d_j>M$ have total weight $O(1/(k+1))$. Testing with $g/P$ proves $C_k(\psi)\ll 2^{-k}/(k+1)$.

Conversely, for every admissible field $g$ one has $\|g\|_\infty\ge1$. Its energy integrand is resolved by the $6M$-grid and $6M\mid6^{k+1}$. Hence~\eqref{eq:rho-h} at $h=k+1$ and the Haar estimate of Section~\ref{sec:pinned} give
\[
 E(g)\ge \frac{E_{\lambda_{\T}}(g)}{2(k+1)}
       \gg \frac{2^{-k}}{k+1}.
\]
Taking the minimum gives the matching lower bound.
\end{proof}

\begin{remark}
The first cell always has mass at least $1/2$ under~\eqref{eq:mu-star}. To see what changes with a uniform bound, consider horizon laws $\nu_h$ with
\[
  \max_u\nu_h(I_m^2(u))\le\omega(m)\quad(h\ge m),\qquad
  \omega(m)\longrightarrow0 .
\]
Suppose that on every fixed mixed grid the two invariance identities eventually hold exactly or their errors tend to zero. Suppose also that for a fixed pin $\psi$, $\int\psi\,d\nu_h\to\Delta_0\ne0$. Take any weakly convergent subsequence. An open arc of radius $2^{-m-1}$ about a point is covered by at most three depth-$m$ cells, also across zero. By the open-set inequality of Portmanteau its limiting measure is at most $3\omega(m)$. Letting $m\to\infty$ proves atomlessness. All finite grid boundaries now have zero limiting mass, so the identities on cells and their pullbacks pass to the limit, as does the fixed nonzero imbalance. The grids generate the Borel sets, hence the limit is jointly invariant. Under exact projective consistency all its cell masses are predetermined. Merely having nonzero imbalances at the individual horizons would allow their limit to vanish.
\end{remark}

\appendix
\section{Finite computation of the pinned minimum}\label{sec:matrix}

For $\mu_*$ and the half-circle pin in Theorem~\ref{thm:energy}(3), put $M=2^k$ and use the suffix variable $z=T_2x$. Then $g(x)=S f_u$ with $u=\lfloor Mz\rfloor$. For $e=\lfloor3\{Mz\}\rfloor$ write
\[
 3u+e=M a+v,\quad 0\le v<M,\qquad
 \sigma_{ue}=(-1)^a=(-1)^{\lfloor(3u+e)/M\rfloor}.
\]
The new suffix is $T_3z$ and the new first sign is $S\sigma_{ue}$. Since $z$ has law $\mu_*$, the weights and pin vector are
\[
 w_{ue}=\mu_*\!\left(\left[\frac{3u+e}{3M},\frac{3u+e+1}{3M}\right)\right),
 \qquad b_u=\mu_*([u/M,(u+1)/M)).
\]
Thus $\int g\psi\,d\mu_*=b^\top f$ and
\[
 f^\top A f=\sum_{u=0}^{M-1}\sum_{e=0}^2 w_{ue}(f_u-\sigma_{ue} f_v)^2=E(g).
\]
The Haar lower bound on this grid makes $A$ positive definite. Solving $A\xi=b$ gives $C_k=1/(b^\top\xi)$ and minimizing vector $C_k\xi$. Direct integration on the $6M$-grid provides a separate computation of the energy.

\subsection*{Code Availability}
The companion file \texttt{verify\_certificates.py} uses integer and rational arithmetic. It checks commuting readings, separation and collisions of sums, reverse decoding, rounded trace and convolution identities, exponent arithmetic, a six-cell tail and entropy bound, triadic multiplicities and Parseval for a trimmed block. It also checks nested tables and smoothing through $h=5$, pinned systems and forecast energies through $k=5$, four further mixtures of Haar and rational grid measures, and a rectangle of iterates on the $37$-point grid. These scripts provide finite algebraic checks; all asymptotic and infinite-scale theorems are proved directly in the text.

\subsection*{Use of generative AI}
The author used generative AI tools to assist with mathematical exploration, proof checking, manuscript editing, and preparation of the companion verification code. The author verified all proofs and computations and takes full responsibility for the content of this paper.

\end{document}